\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=29mm,top=27mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{fancyhdr,xcolor}
\usepackage{hyperref}
\definecolor{ink}{RGB}{22,64,97}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Chucheng Xiang},
  pdftitle={Five-part Borsuk partitions in four dimensions at small and large circumradius},
  pdfsubject={Computer-assisted bounds for sets of prescribed circumradius},
  pdfkeywords={Borsuk problem, discrete geometry, circumradius, diameter partition}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{cert}[theorem]{Certificate}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\trans}{^{\mathsf T}}

\newcommand{\SO}{\operatorname{SO}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rlo}{r_{\mathrm{s}}}
\newcommand{\rhi}{r_{\mathrm{l}}}
\newcommand{\anc}{S_*}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Five-part Borsuk partitions in four dimensions\\[4pt]
at small and large circumradius\par}
\vspace{13pt}
{\large Chucheng Xiang\par}
\vspace{4pt}
{\small \href{mailto:xcc2020@mail.ustc.edu.cn}{\nolinkurl{xcc2020@mail.ustc.edu.cn}}
\quad\textbar\quad
\href{https://orcid.org/0009-0000-3310-5528}{ORCID 0009-0000-3310-5528}\par}
\vspace{7pt}
14 December 2026
\end{center}
\begin{abstract}
Let \(D>0\) and \(R\) be the diameter and circumradius of a bounded
subset of Euclidean four-space. We give computer-assisted proofs that
five parts of strictly smaller diameter suffice if
\(R^2/D^2\le 0.30922\) or \(R^2/D^2\ge 0.36635\).
In the first range we extend Pullagurla's three-phase argument by a new
integer certificate. In the second, we remove a contact of least weight,
bound its height by an inverse Gram matrix estimate, and use a sixth-order
enclosure in the polar frame of the other four contacts. A partition
by ordered coordinate gaps, following Peng and Wu, gives diameter at most
\(0.999983828D\) in the second range. We also prove a four-point
sufficient condition and exhibit a contact lens on which the ordered
rule fails but five asymmetric affine scores succeed. The interval
\(0.30922<R^2/D^2<0.36635\) is not settled in general.
\end{abstract}

\section{Results and scope}
For a bounded set \(K\subset\R^4\) of positive diameter \(D\), put
\[
 R(K)=\min_{o\in\R^4}\sup_{x\in K}\norm{x-o},
 \qquad r=\frac{R(K)^2}{D^2}.
\]
Borsuk's question \cite{Bor} asks, in this dimension, whether every such
set admits a partition into at most five sets of diameter less than \(D\).
The vertices of a regular four-simplex require five. After bounds of
eight \cite{TV} and seven \cite{ABPR}, six were shown to suffice by
Chalmers \cite{Cha} and, independently, Tolmachev \cite{Tol}.
We address two ranges in which one can dispense with the sixth part.

\begin{theorem}\label{thm:main}
Write
\[
 \rlo=\frac{15461}{50000}=0.30922,\qquad
 \rhi=\frac{7327}{20000}=0.36635.
\]
If \(r\le\rlo\) or \(r\ge\rhi\), then \(K\) admits a partition into
at most five sets of diameter strictly less than \(D\).
For \(r\ge\rhi\) the diameters can be bounded by \(0.999983828D\).
\end{theorem}

\begin{theorem}[Four anchors]\label{thm:anchors}
If the closed convex hull of \(K\) contains four points whose own
minimum enclosing radius is at least \(\sqrt{0.3641}\,D\), then
five parts of diameter at most \(0.999912490D\) suffice.
\end{theorem}

Neither theorem assumes finiteness or constant width. The numerical
claims are proved by the finite checks specified below; the geometric
reductions are mathematical arguments, not formal proof scripts.
All terminating decimals in inequalities and certificate parameters
denote exact rational numbers.

\subsection{Comparison with earlier results}
Pullagurla \cite[Theorem~1]{Pul} obtained \(r\le0.3092\). We keep
the rotation subgroups and phase parameters of that proof. The change
is a new exclusion tree at a larger endpoint, verified with the
original checkers. We give the reduction and its parameter checks in
Sections~\ref{sec:small}--\ref{sec:lowcheck} to specify exactly what is
needed from the computation.

For large radius, Peng and Wu \cite[Theorem~1.1]{PW} obtained
\(r\ge0.373\) in version 3.1.0, strengthening the threshold \(0.374\)
of version 3.0.0. Their construction partitions the full contact lens,
the intersection of the enclosing ball with the diameter balls about
the contacts. We use their polar frame and their central and four
peripheral labels. We choose the face differently, retain a constraint
from the omitted contact, and bound a matrix series by averaging
ordered products. When we invoke Theorem~\ref{thm:anchors}, we also
use the width of the \emph{set being partitioned}. Thus we improve the
radius-only sufficient condition for \(K\), not the asserted range
for an entire contact lens. A cover by five balls each of diameter
strictly less than \(D\), as in \cite{Yu}, is a stronger conclusion
than a five-partition.

A related four-contact calculation \cite{Sag} treats \(r\ge0.365\)
when four contacts support the enclosing ball. Theorem~\ref{thm:anchors}
allows recentering at an arbitrary qualifying quadruple. Bounds for
sets with a prescribed number of diameter pairs \cite{Haar} have a
different hypothesis. None of these comparisons asserts optimality.

\subsection{Normalization}
We scale to \(D=1\). Taking the closed convex hull preserves both
diameter and circumradius: balls are closed and convex, and distances
between convex combinations are bounded by the original diameter.
Write \(K\) for this normalized compact convex set. A cover gives a partition by
assigning each point to its first covering set, so that closed pieces
may overlap. Restriction to the original set and rescaling conclude
both arguments. We use Euclidean norms, and the operator norm for
matrices. Balls are closed unless indicated otherwise.

\section{A face chosen by the contact weights}\label{sec:contacts}
Translate the center of the minimum ball to zero. Zero belongs to the
convex hull of the contacts, those \(p\in K\) with \(\norm p^2=r\).
Otherwise a strict separating vector has positive inner product with
all contacts. Moving the center a little along that vector decreases
the maximum distance: use compactness first on a neighborhood of the
contacts, then on its complement. Choose an inclusion-minimal system
of contacts with
\[
 \sum_{i=1}^k\lambda_i p_i=0,\qquad
 \lambda_i>0,\qquad \sum_{i=1}^k\lambda_i=1 .
\]
The selected contacts are affinely independent, so \(k\le5\). As in
\cite{ABPR,Cha}, one has
\begin{equation}\label{eq:variance}
 2r=\sum_{i,j}\lambda_i\lambda_j\norm{p_i-p_j}^2
 \le1-\sum_i\lambda_i^2\le1-\frac1k .
\end{equation}
In particular \(r\le2/5\), and for \(r\ge\rhi\) we have \(k=4\)
or \(5\). Four contacts already give the hypothesis of
Theorem~\ref{thm:anchors}, which we will prove independently.

Suppose \(k=5\). Take \(\mu=\lambda_5=\min_i\lambda_i\) and write
\begin{equation}\label{eq:height}
 p_i=(b_i,-h)\quad(1\le i\le4),\qquad p_5=(Y,T),
 \qquad S=\norm{b_i}^2=r-h^2 .
\end{equation}
Here the horizontal space is three-dimensional, \(h>0\), and
\begin{equation}\label{eq:T}
 T=h(1-\mu)/\mu\ge4h,\qquad
 h^2\le r/16,\qquad \norm Y^2=r-T^2 .
\end{equation}
For \(i\ne j\) set \(\delta_{ij}=1-\norm{p_i-p_j}^2\), and set
\(\delta_{ii}=0\). Let \(\Delta_5=(\delta_{ij})\) and let \(\Delta\)
be its leading four-by-four submatrix. Write \(g=1-2r\). The convention
on the diagonal gives
\begin{equation}\label{eq:gram}
 G=I+\Delta_5=(2\ip{p_i}{p_j}+g)_{ij},
 \qquad G\lambda=g\one .
\end{equation}
In particular \(\lambda_i\le g\). Every row sum of \(\Delta_5\) is
at most \(\rho=g/\mu-1\), by nonnegativity and minimality of \(\mu\).

\begin{lemma}[The lightest contact]\label{lem:light}
In the notation of \eqref{eq:height},
\begin{equation}\label{eq:mu}
 \mu\le\min\left\{\frac15,\ \frac g2+\frac{h^2}{g+2h^2}\right\}.
\end{equation}
\end{lemma}
\begin{proof}
The vectors \((\sqrt2p_i,\sqrt g)\) are independent and have Gram
matrix \(G\). The squared distance of the fifth vector from the span
of the first four is \(2g(T+h)^2/(g+2h^2)\): the horizontal
differences span three dimensions, leaving the distance from
\((\sqrt2T,\sqrt g)\) to the line through \((-\sqrt2h,\sqrt g)\).
By the Schur complement,
\[
 (G^{-1})_{55}=\frac{\mu^2(g+2h^2)}{2gh^2}.
\]
If \(\mu\le g/2\) there is nothing to prove. Otherwise \(\rho<1\)
and the spectrum of \(\Delta_5\) lies in \([-\rho,\rho]\). On this
interval \((1+x)^{-1}\le(1-x)/(1-\rho^2)\). The diagonal of
\(\Delta_5\) vanishes, so \((G^{-1})_{55}\le1/(1-\rho^2)\).
Since \(1-\rho^2=g(2\mu-g)/\mu^2\), this is \eqref{eq:mu}.
\end{proof}

\subsection{The four projected contacts}
Let \(s_0=\sum_{i<j\le4}\delta_{ij}\). We need to know that \(S\)
is the squared \emph{minimum} radius of the four points. It would
not suffice that they lie on a sphere of that radius.

\begin{lemma}\label{lem:face}
If \(r\ge\rhi\) then \(s_0<1\) and zero is a positive convex
combination of \(b_1,\ldots,b_4\). Moreover, with \(d=3/8-S\),
\begin{equation}\label{eq:s}
 0\le d,\qquad s_0\le\frac{16d}{1-8d}.
\end{equation}
\end{lemma}
\begin{proof}
Put \(a_0=(1-\mu)/4\). Removing the deficit terms incident to
contact five from \eqref{eq:variance}, using
\(\sum_{i\le4}\lambda_i\delta_{i5}=g-\mu\), gives the identity
\begin{equation}\label{eq:s-first}
 \frac12\sum_{i\le4}(\lambda_i-a_0)^2+
 \sum_{i<j\le4}\lambda_i\lambda_j\delta_{ij}
 =(1-2\mu)(3/8-r)+3\mu^2/8 .
\end{equation}
Write the two smallest weights among the first four as
\(a_0-z\pm v\). The two others have mean \(a_0+z\). If \(s_0\ge1\)
the left side is at least
\[
 2z^2+v^2+(a_0-z)^2-v^2\ge 2a_0^2/3\ge2/75 .
\]
The right side is strictly smaller: substitute \(r=\rhi\) for an
upper bound, then check \(\mu=0,1/5\) by convexity.

Now all row sums of \(\Delta\) are below one, so
\[
 (I+\Delta)^{-1}\one=(I-\Delta^2)^{-1}(I-\Delta)\one>0
\]
componentwise by the geometric series. Normalize this vector to
weights \(\alpha_i\) of sum one. The horizontal Gram matrix equals
\((I+\Delta)/2+(S-1/2)\one\one\trans\); hence
\(\sum\alpha_i b_i\) is orthogonal to all differences \(b_i-b_j\)
and vanishes. The center is optimal since the weighted mean squared
distance to any center \(x\) is \(S+\norm x^2\).

With \(\alpha_i\) replacing \(\lambda_i\), the variance identity for
these four contacts gives
\[
 d=\frac12\sum_i(\alpha_i-1/4)^2+
       \sum_{i<j\le4}\alpha_i\alpha_j\delta_{ij}.
\]
Writing the two smallest \(\alpha_i\) as \(1/4-z\pm v\) now gives
\[
 d\ge 2z^2+s_0(1/4-z)^2+(1-s_0)v^2
 \ge \frac{s_0}{16+8s_0}.
\]
Here \(S\ge15r/16\), so \(1-8d>0\), as needed.
\end{proof}

Put \(\anc=0.3641\). If \(S\ge\anc\), apply the four-anchor theorem.
By \eqref{eq:T} this covers in particular \(r\ge0.3884\), since
\(15(0.3884)/16=0.364125\). It remains to work with
\begin{equation}\label{eq:domain}
 \rhi\le r\le0.3884,\qquad 0\le h\le0.156,\qquad
 16h^2\le r,\qquad r-h^2<\anc.
\end{equation}
The last condition also ensures \(h>0\).

\section{Uniform inequalities in a tetrahedral frame}\label{sec:polar}
This section treats both the projected tetrahedron and a tetrahedron
of four anchors in its own centered coordinates. Identify the horizontal
space with \(\one^\perp\subset\R^4\). Define
\[
 e=\one/4,\quad P=I-\one e\trans,\quad
 M=P\Delta P,\quad A=(I+M)^{1/2},\quad v=P\Delta e .
\]
Write \(B\) for the matrix with columns \(b_i\). Since
\((BP)\trans BP=P(I+\Delta)P/2\), we can rotate or reflect
horizontal coordinates so that \(BP=AP/\sqrt2\). Furthermore
\(PB\trans Be=v/2\), whence \(Be=A^{-1}v/\sqrt2\). Thus for
every column \(w\) of sum one the polar representation is
\begin{equation}\label{eq:polar}
 \sqrt2\,Bw=A Pw+A^{-1}v .
\end{equation}
The use of this frame and of ordered gaps below follows \cite{PW}.
We will control each gap coefficient directly rather than enclose
each site in a ball of uniform error.

\subsection{Bounds on a parameter rectangle}
Suppose \(l\le r\le u,\ a\le h\le b\), with \(a>0\).
Use the constants
\begin{align}
 G_0&=1-2l,\qquad d_* = 3/8-l+b^2,\qquad s=16d_* /(1-8d_*),\notag\\
 n&=\min\{s,\ G_0(1+\sqrt u/a)-1\},\qquad V=n/4 .
 \label{eq:n}
\end{align}
Only rectangles on which \(0\le s,n<1\) are used.
By Lemma~\ref{lem:face}, \(s_0\le s\). Also
\(\mu=h/(h+T)\ge a/(a+\sqrt u)\). Hence the maximum row sum
of \(\Delta\) is at most \(n\) and \(\norm M\le n\).
The four components of \(\Delta\one\) belong to \([0,n]\);
their variance is at most \(n^2/4\), so \(\norm v\le V\).
For the four-anchor calculation at \(a=b=0\) we simply take \(n=s\).

Write a point as \((x,t)\), with \(\sum x_i=0\), and put
\(q=\norm x^2+t^2\). Temporarily permute coordinates and contact
indices together so \(x_1\ge x_2\ge x_3\ge x_4\).
With \(z_j=x_j-x_{j+1}\) and \(X_j=P\sum_{i=1}^j e_i\) for the
standard basis \(e_i\), we have
\[
 x=\sum_{j=1}^3z_jX_j,\qquad
 \norm{X_j}^2=j(4-j)/4 .
\]
Here \(z_j\ge0\); all scalar products \(X_i\trans X_j\) are
nonnegative. Let \(w_k\) give weight \(1/k\) to the last \(k\)
coordinates and zero to the others, for \(k=1,2,3\).
We seek lower bounds \(C_{kj}\le-2X_j\trans B w_k\) valid for every
permutation. Averaging the \(k\) corresponding inequalities
\(\norm{(x,t)-p_i}^2\le1\) then gives
\begin{equation}\label{eq:averaged}
 q+\sum_{j=1}^3 C_{kj}z_j+(a+b)t
 \le 1-l+(b-a)L_t .
\end{equation}
We use \(L_t=0.61\) for \(u\le0.371\) and \(0.625\) otherwise,
so that \(\lvert t\rvert\le\sqrt u\le L_t\) on \eqref{eq:domain}.
For \(a=b=0\) no bound on \(t\) is needed for this step.

\subsection{A sixth-order enclosure by sampling without replacement}
Fix \(X=X_j,\ w=w_k\) and let \(c_i=\binom{1/2}{i}\).
By \eqref{eq:polar} and \(\binom{-1/2}{i-1}=2i c_i\), the degree
\(N\) truncation of \(\sqrt2 X\trans Bw\) is
\begin{equation}\label{eq:series}
 X\trans w+\sum_{i=1}^N c_i X\trans(P\Delta)^i
                  \bigl(w+(2i-1)e\bigr).
\end{equation}
Indeed \(Pw=w-e\), and \(M^{i-1}v=(P\Delta)^ie\).
Absolute convergence holds since \(\norm M\le n<1\).

For an unordered edge \(f\) of four labels let \(E_f\) have ones in
its two symmetric positions and zeros elsewhere. Write \(E_0=0\).
For \(s>0\) draw \(E_f\) with probability \(\delta_f/s\) and \(E_0\)
with the remaining probability. Draws in this argument are a device
for bounding a polynomial, not a randomized verification.

\begin{lemma}\label{lem:draws}
Let \(W_1,\ldots,W_N\) be independent draws as above. In the sum in
\eqref{eq:series}, replace \((P\Delta)^i\) by
\(s^i P W_1 P W_2\cdots P W_i\). For each count vector of the seven
types, average the resulting sum over all orderings with those counts,
and call the maximum of the averages \(U_{kj}\). The sum in
\eqref{eq:series} is at most \(U_{kj}\), uniformly in \(\Delta\).
\end{lemma}
\begin{proof}
By independence, the expectation of each ordered product is
\((P\Delta)^i\) after multiplication by \(s^i\). No commutation of
random matrices is used. Conditional on the counts, the order is
uniform. Thus the desired sum is a convex combination of the listed
averages. Counts of probability zero can only enlarge their maximum.
If \(s=0\), use zero for the sum.
\end{proof}

We take \(N=6\), so the number of count vectors is
\(\binom{12}{6}=924\). For clarity, the integer recurrence in
\file{large.py} is the following. For a multiset with count vector
\(m\), define \(F_0(m)=I\) and
\[
 F_i(m)=\sum_{f:\,m_f>0}m_f(4PE_f)F_{i-1}(m-\mathbf e_f).
\]
Here \(\mathbf e_f\) removes one draw of type \(f\). The zero type
contributes nothing. Divide by \(4^iN(N-1)\cdots(N-i+1)\) to
obtain the conditional average of the product. The integer vector
\(12(w+(2i-1)e)\) clears all remaining coordinate denominators.

The absolute tail of \eqref{eq:series} is bounded by
\begin{align}
 E_{kj}={}&\norm{X_j}\left[
 \norm{Pw_k}\left(1-\sqrt{1-n}-\sum_{i=1}^N|c_i|n^i\right)\right.\notag\\[-2pt]
 &\hspace{39mm}\left.{}+
 V\left((1-n)^{-1/2}-\sum_{i=1}^N2i|c_i|n^{i-1}\right)\right].
 \label{eq:tail}
\end{align}
This follows by bounding the omitted terms of \(A Pw_k\) and
\(A^{-1}v\) separately by their scalar series at \(-n\).
Since \(\norm{Pw_k}^2=1/k-1/4\), we can take \(C_{kj}\) to be
an outward lower rounding of
\begin{equation}\label{eq:coefficient}
 -\sqrt2\left(
  \frac{\max(k+j-4,0)}{k}-\frac j4+U_{kj}+E_{kj}
 \right).
\end{equation}
The calculation is independent of the labeling of the deficits.

\subsection{The omitted ball}\label{sec:omitted}
For rectangles in \eqref{eq:domain} put
\begin{align*}
 \mu_*&=\min\{1/5,\ G_0/2+b^2/(G_0+2b^2)\},\\
 m&=a(1/\mu_*-1),\qquad Y_*=\sqrt{u-m^2},\qquad
 Z_0=\tfrac{\sqrt3}{2}Y_* .
\end{align*}
The bound in Lemma~\ref{lem:light} is increasing in \(g,h\) here:
\(2(0.156)^2<(1-2\cdot0.3884)^2\). Consequently
\(\mu\le\mu_*,\ T\ge m,\ \norm Y\le Y_*\).
Direct Cauchy--Schwarz gives \(X_3\trans Y\le Z_0\). A more useful
inequality takes account of how large \(T\) can be when this scalar
product is large.

\begin{lemma}\label{lem:cap}
Set
\[
 Z_1=\frac{G_0/\mu_*-1}{4\sqrt2}
       +\frac{\sqrt3}{2}Y_*(1-\sqrt{1-n}),\qquad Z=\min(Z_0,Z_1).
\]
If \(2u+u\sqrt{4u/3}/\sqrt2<1\), every point of the contact lens
satisfies
\begin{equation}\label{eq:cap}
 q-2mt-2Y_*\left(\tfrac{\sqrt3}2 z_1+z_2\right)-2Z z_3\le1-l .
\end{equation}
\end{lemma}
\begin{proof}
With \(Z_0\), use \(\norm{(x,t)-p_5}^2\le1\) and \(T\ge m\)
when \(t\le0\); for \(t\ge0\) the claim follows from \(q\le u\).
For \(Z_1\), let \(w'_i=\delta_{i5}\) for \(i\le4\). Equation
\eqref{eq:gram} gives \(Pw'=\sqrt2 AY\). The nonnegative components of
\(w'\) sum to at most \(\rho\), and \(X_3=(1,1,1,-3)\trans/4\).
As \(\norm{I-A}\le1-\sqrt{1-n}\), we obtain
\[
 X_3\trans Y\le\frac{\rho}{4\sqrt2}
      +\tfrac{\sqrt3}2Y_*(1-\sqrt{1-n})
 \le Z_1+\gamma(T-m),\qquad \gamma=\frac{G_0}{4\sqrt2\,a}.
\]
The second inequality uses \(1/\mu=1+T/h\).
If \(t+\gamma z_3\le0\), the excess term is absorbed by the change
from \(-2Tt\) to \(-2mt\). Otherwise the left side of \eqref{eq:cap}
with \(Z_1\) is at most
\[
 u+2(m\gamma-Z_1)z_3
 \le u+\frac{u}{\sqrt2}\sqrt{4u/3}<1-l,
\]
using \(m\gamma-Z_1\le(1-G_0)/(4\sqrt2)\) and
\(q\ge3z_3^2/4\).
\end{proof}

In \eqref{eq:n}--\eqref{eq:cap}, a square root of \(x\ge0\) is
enclosed between \(j/10^{10}\) and \((j+1)/10^{10}\), where
\(j=\lfloor\sqrt{\lfloor10^{20}x\rfloor}\rfloor\). Norm and error
bounds are rounded up; \eqref{eq:coefficient} is rounded down to a
multiple of \(10^{-7}\). In particular the choice of endpoint for
\(\sqrt2\) in this last multiplication depends on the sign.

\section{Five labels and the large-radius certificate}\label{sec:largecheck}
Given four rational numbers \(\theta_1,\dots,\theta_4\), assign the
central label when
\begin{equation}\label{eq:rule}
 t\ge \theta_1 z_1+\theta_2 z_2+\theta_3 z_3+\theta_4 .
\end{equation}
Otherwise use the \emph{original} index of a largest horizontal
coordinate; break ties by the least such index. For bounds we include
the equality case in both closed regions. A single set of coefficients
is used throughout a rectangle. It is not necessary to choose the
same coefficients for different rectangles.

Define
\[
 H=\begin{pmatrix}
  3&2&1&0\\-1&2&1&0\\-1&-2&1&0\\-1&-2&-3&0\\0&0&0&4
 \end{pmatrix},\qquad
 B_0=\tfrac14 H\trans H,\qquad
 y=(z_1,z_2,z_3,t)\trans .
\]
Thus \(Hy/4=(x,t)\) in sorted coordinates and \(q=y\trans B_0y/4\).
Let \(\sigma_0\) reverse the four horizontal coordinates and
\(\sigma_1\) reverse only the last three, leaving the height fixed.
By rearrangement, for two central points with sorted data \(y,y'\),
their squared distance is at most
\[
 f_0(y,y')=\tfrac1{16}\norm{Hy-\sigma_0 Hy'}^2.
\]
For a common peripheral label the largest coordinates are matched,
giving the corresponding bound \(f_1\) with \(\sigma_1\). This use
of rearrangement is valid even when the two sorting permutations or
the active ball constraints differ.

\subsection{The finite polytope check}
Start from \(0\le z_j\le1\), \(-1\le t\le1\), and intersect with
the appropriate side of \eqref{eq:rule}. The initial bounds follow
from \(q\le0.3884\) and \(q\ge3z_j^2/4\). Besides the score plane,
every constraint to be imposed has the form
\[
 q(y)+p\trans y+c\le0.
\]
At any rational \(v\), the following half-space contains the entire
feasible set:
\begin{equation}\label{eq:tangent}
 (B_0v/2+p)\trans y+c-q(v)\le0 .
\end{equation}
Indeed the difference of the two left sides is \(q(y-v)\ge0\).
Round each endpoint of a current worst vertex pair to a multiple of
\(10^{-4}\) and use the resulting \(v\)'s to add violated cuts.
The rounding chooses tangency points; it does not approximate the
inequality. For the final rational polytope \(P_i\), it suffices to
compute
\begin{equation}\label{eq:vertex}
 \max\{ f_i(y,y'): y,y'\text{ vertices of }P_i\}.
\end{equation}
This follows by writing each argument as a convex combination of
vertices and using convexity separately. Both reversals are
involutions, so unordered pairs, including the diagonal, suffice.

The checker clips using integer homogeneous coordinates. For a cut
\(a\trans p\le0\) in these coordinates, a crossing of \(p\) and \(q'\)
with positive and negative evaluations \(A,B\), respectively, yields
the primitive representative of \(Aq'-Bp\). Vertex generation uses
common tight rows to identify edges. The following independent test
checks the resulting list from the final half-spaces alone.

\begin{lemma}[Completeness test]\label{lem:complete}
Let \(P\) be a bounded polytope in \(\R^d\). Suppose a nonempty
list of distinct feasible points has \(d\) independent tight
normals at each point. For each listed point and every choice of
\(d-1\) independent tight rows, consider the line determined by
those rows. If either direction of that line is feasible for a
positive step, require a second listed point on the line. If all
requirements hold, the list contains every vertex.
\end{lemma}
\begin{proof}
The rank test makes every listed point a vertex. Each incident edge
is cut out by tight rows of rank \(d-1\), including any equations
of the affine hull. On its line only the two endpoints can be
vertices. Thus the list contains every vertex adjacent to any of
its members. The graph of a polytope is connected.
\end{proof}

The routine \file{complete} tests ranks by fraction-free elimination
and computes a line direction by signed minors. Where the tuple is
not shared with another vertex, there must be both a positive and
a negative dot product with the active normals for any nonzero
such direction. The homogeneous coordinates have positive last
entry and greatest common divisor one.

\subsection{Four anchors}
\begin{proof}[Proof of Theorem~\ref{thm:anchors}]
Recenter at the minimum ball of the four points alone, and denote
its squared radius by \(S\). By \eqref{eq:variance}, \(S\le3/8\);
three supporting points would give \(S\le1/3\). Thus all four
are contacts, with positive weights \(\alpha_i\) giving center zero.
Take their span as the horizontal space. Their row identities as
in \eqref{eq:gram} imply
\[
 \alpha_i\le 1-2S,\qquad
 \alpha_i\ge1-3(1-2S)\ge 1-3(1-2\anc).
\]
The variance formula for \(d=3/8-S\) therefore gives
\(s_0\le(3/8-\anc)/(1-3(1-2\anc))^2<1\).
The last step of Lemma~\ref{lem:face} applies, giving
\eqref{eq:s}.

All points of the closed convex hull lie in the four unit balls
about the anchors. Their center-weighted inequality gives
\(q\le1-S\le0.6359\), hence \(z_j\le1\) and \(\lvert t\rvert\le1\).
The extrema of \(t\) differ by at most one. By choosing the sign of
the vertical axis, we can arrange \(t\ge-1/2\) on the set.
This is the step that need not hold on the full intersection of
the four balls.

Use only the three inequalities \eqref{eq:averaged} for
\((l,u,a,b)=(0.3641,0.375,0,0)\) and the initial box with
\(-1/2\le t\le1\). In particular there is no constraint \(q\le u\).
Use the score
\[
 \theta=(0.45379091,\ 0.44534610,\ 0.24497089,\ 0.00350339).
\]
The exact check \file{criterion} gives 74 central vertices and 88
peripheral vertices. The upward diameter bounds from
\eqref{eq:vertex} are respectively \(0.999833232\) and
\(0.999912490\), proving the claim.
\end{proof}

\subsection{The covering table}
\begin{cert}\label{cert:large}
The 149 rows of \file{certificates/large.json} cover
\eqref{eq:domain}. For each row the three inequalities
\eqref{eq:averaged}, the omitted-ball constraint \eqref{eq:cap}
and \(q\le u\), together with \eqref{eq:rule}, give both diameter
bounds strictly below \(0.999983828\).
\end{cert}
\begin{proof}[Verification]
Each row is \((l,u,a,b,\theta)\) with rational endpoints and four
decimal coefficients. Sorting the endpoints together with the edges
of \([\rhi,0.3884]\times[0,0.156]\) gives 330 elementary closed
rectangles. For an elementary rectangle \([l',u']\times[a',b']\)
the checker tests, in order:
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Test & Count\\
\midrule
\(l'-(b')^2\ge\anc\) (four anchors) & 91\\
\(16(a')^2>u'\) (impossible by \eqref{eq:T}) & 9\\
Contained in one row of the table & 230\\
\bottomrule
\end{tabular}
\end{center}
Thus closed boundaries are checked, not just area. Each row is then
verified independently by the two polytope checks. The largest result
occurs on
\[
 [0.36635,0.3665]\times[0.072,0.076],\quad
 \theta=(0.43946432,0.36838286,0.20035981,-0.00411657).
\]
The two vertex counts are 54 and 81. The peripheral comparison
gives the larger squared bound, \(0.999967654462\ldots\).
The program compares the exact maximum to \(0.999983828^2\).
The search that suggested the rows is not used by this check.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for \(r\ge\rhi\)]
With four contacts, or with \(S\ge\anc\) after deletion of a
lightest contact, apply Theorem~\ref{thm:anchors}. Otherwise
Lemma~\ref{lem:face} and \eqref{eq:T} put the parameters in
\eqref{eq:domain}. A row given by Certificate~\ref{cert:large}
applies to every point of the set, and the five labels give the
claimed partition.
\end{proof}

\section{Small radius: excluding bad orientations}\label{sec:small}
Here the set need only lie in \emph{some} ball of squared radius
\(\rlo\). Use its center as origin and work throughout this section
at the fixed value \(r=\rlo\). The reduction is due to
Pullagurla \cite[Section~3]{Pul}. We give the details at the
new endpoint; the change of radius affects the feasible directions,
the minimum lengths of the endpoints, and the finite checks.

Let \(v_1,\ldots,v_5\) be unit regular simplex vectors in
\(\R^4\), with pairwise inner products \(-1/4\). The \(j\)-th
closed cone is
\[
 C_j=\{x:\ip{x}{v_j}\ge\ip{x}{v_i}\text{ for all }i\}.
\]
It is generated by \(a_i=-v_i\), \(i\ne j\): the four generators are
independent and the inequalities on their coefficients are exactly
nonnegativity. An orientation \(Q\in\SO(4)\) is bad if a diameter
pair of \(K\) lies in the same \(QC_j\). It suffices to find one
orientation that is not bad, since the five intersections are
compact. We will bound the Haar probability of the bad orientations.

\subsection{Localizing an endpoint}
Undo the rotation. If \(tu,\tau w\) form a diameter pair in one
cone with \(u,w\) unit, both \(t,\tau\) are positive and at most
\(\sqrt r\). Since \(2r<1\), \(\ip uw<0\), and
\begin{equation}\label{eq:M}
 -\ip uw\ge M=\frac1{2r}-1=\frac{9539}{15461},
 \qquad M^2=\frac{90992521}{239042521}>\frac38 .
\end{equation}
Relabel the four generators of the cone and write
\(u=p/\norm p\), \(p=\sum_{i=1}^4 p_i a_i\), with \(p_i\ge0\),
\(\sum p_i=1\). Here the \(p_i\) are scalars, unrelated to the
contacts in Section~\ref{sec:contacts}. Let \(b\) be the nearest
point in the cone to \(-p\). Then \(-p-b\) is orthogonal to \(b\)
and has nonpositive inner product with the generators. It follows
that \(\nu=\norm b/\norm p\) is the greatest possible negative
cosine against a unit vector in the cone, since \(\norm b>0\)
by \eqref{eq:M}. In particular \(\nu\ge M\).

\begin{lemma}\label{lem:two}
Exactly two generators have positive coefficients in \(b\).
If their indices are 3 and 4, set
\[
 s=p_3+p_4,\quad d=p_1-p_2,\quad f=p_3-p_4,\qquad
 W=9-30s+30s^2+15d^2+15f^2.
\]
Then
\begin{equation}\label{eq:smallbox}
 0\le s\le1/10,\quad |d|\le(1-s)/3,\quad |f|\le s,\qquad
 \nu^2=\frac{(2-5s)^2+15f^2}{W}.
\end{equation}
\end{lemma}
\begin{proof}
Four active generators would imply \(b=-p\), impossible in this
pointed cone. On the active span \(b\) is the orthogonal projection.
For the singleton \(4\), put \(S_3=p_1+p_2+p_3\); feasibility gives
\(S_3\ge4p_4\). The Gram matrix gives
\[
 \tfrac38\norm p^2-\norm b^2
 =\tfrac5{32}\sum_{1\le i<j\le3}(p_i-p_j)^2
     +\tfrac5{16}p_4(S_3-2p_4)\ge0 .
\]
For active set \(2,3,4\) the coefficients of \(b\) are
\(p_1/2-p_i\), \(2\le i\le4\). Now
\[
 \tfrac38\norm p^2-\norm b^2
 =\tfrac58\left\{\sum_{i=2}^4 p_i(p_1/2-p_i)
              +\tfrac12\sum_{2\le i<j\le4}p_i p_j\right\}\ge0 .
\]
Both cases contradict \eqref{eq:M}.

For two active generators the projection coefficients are
\((2-5s\mp3f)/6\), so \(5s+3|f|\le2\). The residual inequalities
at generators 1 and 2 give \(p_i\ge(1-s)/3\), \(i=1,2\).
Expansion gives \(24\norm p^2=W\) and the formula for \(\nu^2\).
It decreases with \(d^2\) and increases with \(f^2\). For
\(1/4\le s\le 2/5\) substitute \(d=0,\ |f|=(2-5s)/3\) to get
\[
 \nu^2\le\frac{8(2-5s)^2}{215s^2-190s+47}\le\frac8{23}.
\]
The last rational function is nonincreasing there, by differentiation.
For smaller \(s\), substitute \(|f|\le s\) to obtain
\begin{equation}\label{eq:smallL}
 15M^2d^2\le L(s)=4-20s+40s^2-M^2(9-30s+45s^2).
\end{equation}
The quadratic is convex and negative at both \(1/10\) and \(1/4\).
This proves the claim.
\end{proof}

The complementary indices \(I=\{1,2\}\) form the leading pair of
the endpoint. The unit bisector \(w_I\) of the two leading rays has
inner product \(C=(3-5s)/\sqrt W\) with \(u\). In fact
\[
 4(3-5s)^2-9(4-20s+40s^2)=20s(3-13s)\ge0,
 \qquad C\ge3\nu/2\ge3M/2>0.92 .
\]
If the leading pairs of two endpoints coincide or overlap, their
bisectors have inner product 1 or \(1/6\). The angle between the
endpoints is then at most
\(\arccos(1/6)+2\arccos(0.92)<\arccos(-3/5)\).
The latter comparison follows on expanding the cosine and squaring
the positive sides of the resulting inequality. This contradicts
\eqref{eq:M}; hence the pairs are disjoint. The omitted simplex
index and a division of the other four indices into two unordered
pairs give \(5\cdot3=15\) labels.

\subsection{Rotating two leading pairs}
For a fixed label \(\{I,J\}\), order the pairs once and identify
them with \(12,34\). In the bisector plane choose orthonormal axes
with \(w_I=(1,0)\) and \(w_J=(-2/3,\sqrt5/3)\); the remaining axes
are the normalized differences \(a_1-a_2,a_3-a_4\).
Write
\[
 U(s,d,f)=\frac{(3-5s,\sqrt5\,s,\sqrt{15}\,d,\sqrt{15}\,f)}{\sqrt W}
          =(C,Z,P_1,P_2).
\]
An \(I\)-leading direction has this form. For the other direction
use \(V=\mathcal J U\), with the exchange map
\[
 \mathcal J(C,Z,P_1,P_2)=
 \left(\frac{-2C+\sqrt5 Z}{3},\frac{\sqrt5 C+2Z}{3},-P_2,-P_1\right).
\]
This orthogonal involution exchanges the pairs and reverses their
within-pair orders. Let \(R_\phi\) rotate the bisector plane by
\(\phi\), fixing the other two axes. Then
\(\mathcal J R_\phi\mathcal J=R_{-\phi}\).

Call an endpoint \emph{admissible} if it has the appropriate form
\(tU\) or \(tV\), satisfies \eqref{eq:smallbox}, \(\nu^2\ge M^2\),
and
\begin{equation}\label{eq:length}
 \frac{1-r}{\sqrt{1-r+r\nu^2}+\sqrt{r\nu^2}}\le t\le\sqrt r .
\end{equation}
This lower bound follows by solving
\(1\le t^2+r+2t\sqrt r\,\nu\). It is necessary for an endpoint
of a bad pair, not a claim that every admissible endpoint is realized.

For independent triples indicated by unprimed and primed letters,
\begin{align}
 -\ip{U}{R_\phi V'}={}&
 k(\phi)(CC'-ZZ')-l(\phi)(CZ'+ZC')+P_1P_2'+P_2P_1',\label{eq:angle}\\
 k(\phi)={}&(2\cos\phi+\sqrt5\sin\phi)/3,\notag\\
 l(\phi)={}&(\sqrt5\cos\phi-2\sin\phi)/3.\notag
\end{align}
For \(0\le\phi\le a_2=0.175\), \(k,l>0\),
\(k'=l,\ l'=-k\), and \(CC'-ZZ'>0\) since \(C,C'>0.92\)
and \(0\le Z,Z'<0.4\). Thus the distance between admissible
\(tU\) and \(R_\phi t'V'\) is strictly increasing in this range.

\begin{cert}[Phase exclusions]\label{cert:phases}
Set \(b=1.5,\ h_0=0.13962,\ \beta=0.112,\ \delta=0.02762\).
At \(r=\rlo\) the following hold.
\begin{enumerate}
\item For admissible \(x\) of type \(I\) and \(y\) of type \(J\),
\(\norm{x-R_\phi y}>1\) for \(a_2\le\phi\le b\).
\item There are no four admissible endpoints \(x_1,y_3,x_2,y_2\)
of types \(I,J,I,J\), respectively, with \(d_1\ge|d_3|\) and
\begin{equation}\label{eq:bad}
\begin{aligned}
 \norm{x_1-R_{h_0}y_3}&\le1,&\qquad
 \norm{x_2-R_{\delta}y_3}&\le1,\\
 \norm{x_1-R_{\beta}y_2}&\le1,&
 \norm{x_2-y_2}&\ge1 .
\end{aligned}
\end{equation}
Here \(d_1,d_3\) are the \(d\)-coordinates for \(x_1,y_3\).
\end{enumerate}
\end{cert}
We detail the verification in Section~\ref{sec:lowcheck}.

\begin{proof}[Proof of Theorem~\ref{thm:main} for \(r\le\rlo\)]
Fix one label and a base orientation \(Q\). On the circle of
orientations \(QR_\phi\) let \(E\) consist of phases admitting a
diameter pair of that label. It suffices to use the larger
set for which there are admissible \(x,y\) of the designated types
with \(QR_\phi x,QR_\phi y\in K\) and \(\norm{x-y}=1\).
Use this latter definition; it is compact by projection of a compact
incidence set. By the first exclusion, two phases in \(E\) cannot
have circular separation in \([a_2,b]\): pair the earlier \(I\)
endpoint with the later \(J\) endpoint along the shorter arc.

Since \(2a_2<b\), separation less than \(a_2\) is an equivalence
relation on \(E\). Each class can be lifted to an arc of length
less than \(a_2\): lift about one of its points to \((-a_2,a_2)\)
and apply the forbidden separation to its extreme points. The
classes are compact, as the complementary classes are separated by
more than \(b\). Translate the phase origin so a class has extremes
0 and \(h<a_2\), absorbing the base rotation into \(K\).

If \(h\le h_0\) the class has measure at most \(h_0\).
Otherwise choose an \(I\) endpoint \(x_1\) at zero and a \(J\)
endpoint \(R_h y_3\) at \(h\). We may arrange \(d_1\ge |d_3|\).
Indeed, if \(|d_3|>|d_1|\), apply \(\mathcal J R_{-h}\) to all the points;
this exchanges the roles and sends phase \(m\) to \(h-m\), preserving
the measure of the class. If
needed, negate the last two axes simultaneously to change the
sign of \(d_1\). These operations preserve the endpoint conditions
and distances.

A phase \(m\in[\beta,h-\delta]\) in the class would have a diameter
pair \(R_m x_2,R_m y_2\). The three cross distances between the
chosen points are at most one. Reducing their phase differences
from \(h,h-m,m\) to \(h_0,\delta,\beta\), respectively, preserves
these inequalities by monotonicity. This contradicts
\eqref{eq:bad}. The class therefore has measure at most
\(\beta+\delta=h_0\).

Distinct successive classes have intervening gaps longer than \(b\).
There are at most four, as \(5b>2\pi\). With at most three classes
the measure is at most \(3h_0\), and \(45h_0=6.2829<2\pi\).
With four classes it is at most \(2\pi-4b<2/7<2\pi/15\).
Thus the uniform upper bound on each circle is strictly below
\(2\pi/15\). Averaging over \(Q\) by right invariance of Haar
measure shows that a given label has probability less than \(1/15\).
The subgroups can depend on the label. The union bound gives a
good orientation, proving the small-radius assertion.
\end{proof}

\section{The small-radius certificate}\label{sec:lowcheck}
We describe the proof of Certificate~\ref{cert:phases}. The input
\file{certificates/small.tree} is a subdivision with rational
witnesses, not a list of sampled directions. The format and the
three checking programs are those of \cite{Pul}. For verification
one may use the arbitrary-precision Python implementation alone;
it needs no fixed-word-size assumption.

\subsection{Interval enclosures}
For each endpoint start with
\([0,1/10]\times[-1/3,1/3]\times[-1/10,1/10]\) in \((s,d,f)\).
The implementation rounds these bounds outwards on a grid of mesh
\(10^{-7}\). Only feasible points need be retained. Inequality
\eqref{eq:smallL} bounds \(d^2\) using the smallest \(s\), and
bounds \(s\) using the smallest \(|d|\), since \(L'(1/10)<0\)
and \(L\) is convex. Also enforce \(|f|\le s\). For the remaining
upper bound on \(\nu^2\) use the smallest \(s,|d|\) and largest
\(|f|\). To see the required monotonicity, on the initial box
\[
 W^2\partial_s(\nu^2)=
 -150s^2+210s-60+15(50s-20)d^2+15(10-10s)f^2<0 .
\]
The signs for \(d^2,f^2\) follow directly from
\eqref{eq:smallbox}. Reject a box if its upper bound falls below
\(M^2\). Substitution of the same upper bound in \eqref{eq:length}
gives a lower bound on the radial variable.

For bounding \(U\), note that
\(W=(3-5s)^2+5s^2+15d^2+15f^2\).
The coordinate \(C\) decreases in \(s,|d|,|f|\);
\(Z\) increases in \(s\) and decreases in \(|d|,|f|\).
The magnitude of the third coordinate increases in \(s,|d|\)
and decreases in \(|f|\), and likewise with \(d,f\) exchanged
for the fourth coordinate. Enclose the signed coordinates accordingly.
The verifiers use integer square roots and directed integer division.
The map to \(V\) uses the displayed formula for \(\mathcal J\).

For the first exclusion use the minimum of \(k\) at the endpoints
of \([a_2,b]\), since \(k>0\) and \(k''=-k\), and an upper bound
for \(|l|\) at the endpoints, since \(l'=-k\).
The last two products in \eqref{eq:angle} may be replaced by the
negative sum of their absolute upper bounds. Thus the two-phase
check can use nonnegative \(|d|,|f|\), with the signs restored
adversarially, and subdivide the \(s,|d|\) intervals at each endpoint.
If a lower bound \(\gamma>0\) on the negative cosine is obtained
and \(t_1,t_2\) are the radial lower bounds, the test is
\[
 t_1^2+t_2^2+2t_1t_2\gamma>1 .
\]
In the three-phase check at \(h_0\), signed interval products are
used instead. All trigonometric bounds in the Python check use
rational Taylor sums with alternating remainders; the comparisons
with \(\pi\) use Machin's identity.

\subsection{The three-phase subdivision}
The twelve parameters are the four triples in the order
\(x_1,y_3,x_2,y_2\). The first \(d\)-coordinate starts at zero
on its lower side. A split records a block, a coordinate and an
interior grid point. Both children include the common boundary.
A leaf may be rejected because an endpoint has no feasible direction,
because \(d_1\ge |d_3|\) fails throughout, or because the first
distance in \eqref{eq:bad} is strictly above one throughout. The
remaining leaves carry the following quadratic argument.

Let \(g_1,g_2,g_3\) denote one minus the squared distances at
\(h_0,\delta,\beta\), respectively, and \(g_4=\norm{x_2-y_2}^2-1\).
Write \(G_i\) for the symmetric matrices of these forms in the
homogeneous vector \(w=(x_1,y_3,x_2,y_2,1)\in\R^{17}\).
For \(i\le3\) round the sine and cosine in the off-diagonal blocks
with absolute error at most \(\eta=10^{-12}\), giving
\(\widetilde G_i\). For two endpoint vectors \(a,b\), the resulting
error is bounded by
\[
 2|\ip{a}{\Delta R\,b}|
 \le 2\eta(\norm a^2+\norm b^2),
\]
since \(\norm{\Delta R}\le2\eta\). Put
\[
 E=2\eta\,\diag\big((\lambda_1+\lambda_3)I_4,
       (\lambda_1+\lambda_2)I_4,\lambda_2 I_4,\lambda_3 I_4,0\big).
\]
Here \(\lambda_i\) are nonnegative certificate multipliers, not
contact weights. Each leaf supplies these multipliers and a form
\[
 w\trans\Phi w=c+\sum_{j=1}^4
      \bigl(w_j\trans Q_j w_j+2b_j\trans w_j\bigr),
\]
where \(w_j\) is the \(j\)-th four-dimensional block, together
with rational upper bounds \(m_j\). The three assertions checked are
\begin{align}
 \Phi-G_4-\sum_{i=1}^3\lambda_i\widetilde G_i-E
     &\succeq0, \label{eq:psd}\\
 w_j\trans Q_j w_j+2b_j\trans w_j&\le m_j
             \quad\text{on its admissible block},\label{eq:quad}\\
 c+\sum_{j=1}^4m_j&<0. \label{eq:strict}
\end{align}
If the three upper distance bounds in \eqref{eq:bad} held,
\[
 g_4\le g_4+\sum_{i=1}^3\lambda_i g_i
      \le w\trans\Phi w\le c+\sum_j m_j<0 ,
\]
contradicting the fourth inequality.

After clearing denominators the Python checker tests
\eqref{eq:psd} by positive leading principal minors, with exact
division in fraction-free elimination. In fact all these matrices
are positive definite. The two C programs instead check a supplied
triangular factor and a symmetric residual \(R\) satisfying
\(R_{ii}\ge\sum_{j\ne i}|R_{ij}|\), which suffices for
positive semidefiniteness.
For \eqref{eq:quad} bound \(w_j=t(u_0+\xi)\) with \(u_0\) the
midpoint of an enclosing direction box. The exact decomposition is
\[
 t^2u_0\trans Q_j u_0+2t b_j\trans u_0
 +2t(tQ_j u_0+b_j)\trans\xi+t^2\xi\trans Q_j\xi .
\]
Bound the first two terms as a univariate quadratic, including its
interior maximum if concave. For the linear error use the larger
absolute endpoint value of each affine coefficient, and for the
quadratic error use the positive diagonal parts and the absolute
off-diagonal terms. Subdivide the direction box when this is
insufficient. This step does not discretize the radial variable.

\begin{proof}[Verification of Certificate~\ref{cert:phases}]
The exact counts below are for \(30922/100000\), not for the
previous certificate at \(773/2500\).
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Check & Count\\
\midrule
Direction concentration leaves & 6\\
Two-phase interval leaves & 1,651\\
Three-phase tree nodes & 178,617\\
\quad Splits & 89,308\\
\quad Infeasible endpoint leaves & 68\\
\quad Ordering leaves & 1,581\\
\quad Single-distance leaves & 85,086\\
\quad Quadratic leaves & 2,574\\
Three-dimensional leaves for \eqref{eq:quad} & 29,925,981\\
\bottomrule
\end{tabular}
\end{center}
All three programs accept the tree. Its smallest value of
\(-c-\sum m_j\) on a quadratic leaf is \(6\cdot10^{-8}\).
This last number is slack in \eqref{eq:strict}, not a bound
on the decrease in diameter.
\end{proof}

\section{Reproducibility and limitations}\label{sec:replay}
The accompanying release contains the two proof inputs and their
offline checkers. At small radius we started with Pullagurla's tree,
re-evaluated the interval bounds, subdivided failed leaves, and
searched for replacement quadratic witnesses using nearby forms
and a log-determinant barrier. At large radius we varied the score
on each rectangle and subdivided where the outer polytope bounds
did not certify a strict inequality. The decisions of these searches
are not part of the proof.

From the root of the release, run
\begin{quote}\ttfamily
python3 -I -B verify.py large\\
python3 -I -B verify.py small-python\\
CC=clang python3 -I -B verify.py small-c
\end{quote}
The first two commands require only the Python standard library.
They check \file{large.json} and \file{small.tree}, respectively.
The third compiles and runs two additional checks of the latter
file using 128-bit integers. The driver pins the input digests
and checks the small-radius header. The matrix and interval checks
are what establish the inequalities, not the digests.
The large-radius check also verifies the example in the appendix.

These are computer-assisted proofs of the two stated sufficient
conditions. The outcomes concern the original sets, with no
assumption on the number of diameter pairs. They give neither
a conclusion throughout \(\rlo<r<\rhi\) nor a lower bound showing
that any set in this interval requires six pieces.

\paragraph{Acknowledgment and provenance.}
The small-radius certificate is derived from the data of
\cite{Pul}; the three original checkers are redistributed under
their original license. The high-radius argument uses the polar
coordinate and rearrangement method of \cite{PW}. Automated
assistance was used in developing the arguments, software and
exposition. The author is responsible for the claims.

\appendix
\section{A limitation of the ordered rule}\label{sec:lens}
One might seek to continue the large-radius argument by optimizing
the threshold in \eqref{eq:rule} more carefully. The following
example separates an obstruction to that rule from an obstruction
to partitioning a lens.

\begin{proposition}\label{prop:lens}
There is a five-contact system of squared radius \(0.3655\) for
which the following rule cannot partition the entire contact lens
into pieces of diameter less than one: delete a lightest contact,
use the polar frame above, assign the central color if
\(t\ge F(z_1,z_2,z_3)\), and otherwise use the index of a largest
coordinate. This holds for every function \(F\). Nevertheless five
affine scores, not constrained by this symmetry, suffice even if
all six ball radii are increased by \(10^{-4}\).
\end{proposition}
\begin{proof}
Put \(r=0.3655,\ h=0.038,\ g=1-2r\), and define
\[
 \mu=g/2+h^2/(g+2h^2),\quad
 \nu=(1-2\mu-g)/2,\quad
 \rho=g/\mu-1,\quad \delta=g/\nu-1 .
\]
Use the orthonormal horizontal basis
\[
 (1,0,0,-1)/\sqrt2,\quad(0,1,-1,0)/\sqrt2,\quad
 (1,-1,-1,1)/2.
\]
In this basis put \(c=1/\sqrt{8+4\delta}\),
\(k=\sqrt{1-\delta}/2\), and
\[
 b_{1,4}=(\pm1/2,0,c),\qquad
 b_{2,3}=(0,\pm k,-(1+\delta)c).
\]
Take \(p_i=(b_i,-h)\) for \(i\le4\), and
\(p_5=(\rho b_1,h(1/\mu-1))\). Direct substitution gives positive
weights \((\mu,\nu,\nu,g,\mu)\) of sum one balancing the origin.
The five points are affinely independent, of squared norm \(r\);
the only nonzero deficits are \(\delta_{15}=\rho\) and
\(\delta_{23}=\delta\), both in \((0,1)\).
For deletion of 5, the displayed
basis diagonalizes \(P\Delta P\) with eigenvalues \(0,-\delta,
\delta/2\); the centered site matrix has the corresponding positive
singular factors of \eqref{eq:polar}. This verifies the frame,
including the sign convention. The positive polar factor determines
the horizontal identification uniquely on \(\one^\perp\). The
isometry exchanging 1 and 5 therefore carries the test to that
for the other lightest contact, up to a relabeling.

Let \(L\) be the intersection of the ball about zero of radius
\(\sqrt r\) and the five unit balls about these contacts. The
following triples of gaps and heights are in units of \(10^{-5}\):
\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
& \(z_1\)& \(z_2\)& \(z_3\)& \(t\)\\
\midrule
\(A\)&23&48714&2529&18445\\
\(B\)&23&0&29899&\(-54606\)\\
\(C\)&23&0&29899&38000\\
\bottomrule
\end{tabular}
\end{center}
Recover descending coordinates by \(Hy/4\) as in
Section~\ref{sec:largecheck}. Reorder the four horizontal entries
of \(A\) as \(1243\) and \(3421\) to obtain \(U,V\), respectively;
use \(1432\) for \(B\) and \(4132\) for \(C\) to obtain \(W,Z\).
Here a string lists the indices to read in order. The script
\file{lens.py} encloses each radical by consecutive multiples of
\(10^{-16}\) and verifies all 24 ball inequalities with squared
slack at least \(0.000236196\). Moreover
\[
 \begin{aligned}
 \norm{U-V}^2&=1.0002280436,&
 \norm{U-W}^2&=1.0002266806,\\
 \norm{W-Z}^2&=1.0366523404 .
 \end{aligned}
\]
If \(U\) is central then \(V\) is too. If \(W\) is central then
so is \(Z\), which has the same gaps at a greater height. Both
alternatives are impossible. But \(U,W\) have the same unique
largest-coordinate index, giving the last contradiction.

For the positive assertion take the five rows in \file{asymmetric.py}
as affine scores on the three orthonormal coordinates and the
height, with the last column the intercept. Assign a maximizing
score. The checker rounds \(c,k,\sqrt r\) down at mesh \(10^{-10}\)
and increases all the rounded radii by \(10^{-4}+10^{-9}\);
this covers the requested enlargement since the center errors
are below \(3\cdot10^{-10}\). Start with \([-1,1]^4\), intersect
with the four score half-spaces for each cell and add tangents
to the ball inequalities, now in ordinary orthonormal coordinates
at mesh \(10^{-5}\).
Lemma~\ref{lem:complete} checks the final lists. Rounding each
vertex coordinate down at mesh \(10^{-7}\) changes a difference
vector by at most \(2\cdot10^{-7}\) in norm. With one additional
mesh unit for the integer square root, the five upper bounds are
\[
 0.9957305,\quad 0.9947846,\quad 0.9955036,\quad
 0.9970001,\quad 0.9991642 .
\]
This proves the assertion for this particular enlarged lens.
\end{proof}

The points witnessing failure of the ordered rule cannot all belong
to a set of diameter one. Proposition~\ref{prop:lens} is neither a
counterexample to Borsuk's conjecture nor an obstruction to using
additional information about the original set.

\end{document}